\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\newcommand{\kiwititle}[2]{\title[#1]{#2}\hypersetup{pdftitle={#2}}}
\newcommand{\declaration}[1]{\par\addvspace{\smallskipamount}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\kiwirunningheads
\newtheorem{mainthm}{Theorem}
\newtheorem{orbitLemma}{Lemma}
\kiwititle{Monadic NIP and orbit growth}{Monadic NIP and exponential orbit growth without an arity bound}
\kiwiauthor
\date{January 3, 2027}

\begin{document}
\begin{abstract}
A countably infinite $\omega$-categorical structure in a countable language is monadically NIP exactly when its automorphism group has at most exponentially many orbits on $n$-element sets. Otherwise there are at least $(cn/(\log n)^2)^n$ orbits for all large $n$. We bound complete types across cuts associated with indiscernible sequences and glue finite configurations using automorphisms supported on either side of a cut. This avoids a bound on the arities of the relations.
\end{abstract}
\maketitle

\Needspace{10\baselineskip}
\section*{Part I. Counting finite sets}
\setcounter{section}{0}
\renewcommand{\theHsection}{I.\arabic{section}}
\renewcommand{\thesection}{I.\arabic{section}}

\section{The problem}

An automorphism group can have only finitely many orbits on sets of each fixed size and yet have extremely rapid growth as the size varies. We show that the exponential regime can be recognized by expanding the structure by arbitrary unary predicates. The language may contain relations of unbounded arity.

For a countably infinite $\omega$-categorical structure $M$ in a countable language let $G=\operatorname{Aut}(M)$ and let $f_M(n)$ count $G$-orbits on $n$-element sets.

Here $\omega$-categoricity is equivalent to having only finitely many
orbits on $n$-tuples for each $n$. A formula has the independence
property if varying its parameters can cut out all subsets of arbitrarily
long finite lists of tuples. A theory is NIP if no formula has this property.

\begin{mainthm} The following are equivalent.

\begin{enumerate}
\item $M$ is monadically NIP (every expansion of a model of its theory by unary predicates is NIP).
\item For some $C$ one has $f_M(n)\le C^n$ for all $n\ge 1$.
\end{enumerate}

If these conditions fail then, for some $c>0$ and all sufficiently large $n$,
\[
 f_M(n)\ge \left(\frac{c n}{(\log n)^2}\right)^n .
\]
\end{mainthm}

This proves Braunfeld's Conjecture~2~\cite{Braun}, also stated
after Theorem~1.4 of Bodor~\cite{Bodor}. For countable homogeneous
$\omega$-categorical relational structures this is the equivalence
of clauses (1) and (2) of Braunfeld and Laskowski's Conjecture~1
\cite{Char}. Indeed, orbits of finite sets correspond to isomorphism
types in the age, with a bounded size shift for finitely many named
constants. As explained in~\cite[Remark 5.4]{Char}, this yields the
exponential-to-factorial gap for homogeneous structures conjectured
by Macpherson~\cite[Conjecture 3.5]{Mac}. Companion papers treat
labelled well-quasi-ordering, strengthening clause (3) under (1)
\cite{WQO}, and existence of growth rates~\cite{Limits}.

Braunfeld and Laskowski~\cite[Theorem 5.3]{Char} give (2) implies (1)
by passing to the canonical relational presentation. For hereditary
classes of relational structures the factorial lower bound holds
without quantifier elimination~\cite[Theorem 5.3]{Exist}. Our
quantitative bound uses the coding of Braunfeld and Laskowski and
the graph-counting bound of Cameron, Prellberg and Stark~\cite{CPS}. For the converse, Braunfeld~\cite[Theorem 1.1]{Braun}
proved the stable case, with subexponential growth for monadically
stable structures. There is also an equivalence between monadic NIP and
at most exponential growth for hereditary classes of finite ordered
graphs~\cite{ST,Bonnet}. Without comparable hypotheses the implication
can fail, as witnessed by graphs of maximum degree five~\cite[Section 5]{Exist}.

Part P proves the two-sided type bound and the order and cut lemmas
used here and can be read independently of Part I.

In bounded relational complexity, one can try to describe a diagram by a binary tree carrying small-arity colour tables. Here this would leave tables of unbounded arity. Instead we glue \emph{whole finite configurations}. The groups actually supported on each side of a cut will act oligomorphically. Taking a finite-index residual deals with any finite quotients coupling the two sides, without a finiteness assertion about the total profinite quotient. For indiscernible sets, the key is to forget the parameter selecting one branch when recursing on all the other branches.

\section{Inputs and notation}

We use the numbering of the linked corrected text of~\cite{Char}
and the linked manuscript of~\cite{Ind}. Sections marked P belong
to the second part. A section number without a letter refers to the
part in which it appears.

Assume (1) through Section~I.8. We work in the countable model $M$, using a monster model (a sufficiently saturated and strongly homogeneous elementary extension) when matching infinite indiscernibles, applying compactness or moving entire sequences. Finite tuples in $M$ with equal complete types over finite parameters are matched in $M$ by automorphisms fixing those parameters. The number of types at each fixed finite arity over the empty set is finite.

We use the following results and terminology.

\begin{itemize}
\item Braunfeld and Laskowski (Theorem 2.12)~\cite{Ind}: an indiscernible sequence without endpoints indiscernible over each of a set of singleton parameters separately is indiscernible over that set (\emph{triviality}); no singleton breaks two mutually indiscernible sequences (\emph{exclusion}). Here a break means failure of indiscernibility on naming that singleton. A sequence is indiscernible if equal-length increasing lists have equal types. An indiscernible set requires this for all reorderings as well. For such sets triviality applies with arbitrary orderings of type $\mathbb Q$, comparing two arbitrarily ordered lists via the same disjoint third list if needed.
\item Section~P.2: for any countably infinite indiscernible set $K$ of singletons and any singleton $y$, removing at most one term from $K$ makes it an indiscernible \emph{set} over $y$. Such a $K$ and a \emph{carrier} (a $\mathbb Q$-indexed indiscernible sequence of distinct singletons which is not an indiscernible set) cannot share four terms.
\item For a carrier $I$, let $X(I)$ be the set of singletons breaking $I$. Sections~P.2--P.4: $I\subseteq X(I)$; breaks persist after finite deletions; for a fixed $h$ the following frame property holds. If $I,J$ share an ordered list of $2h$ terms and $L$ is any $\mathbb Q$-indexed subsequence of $J$ between the two halves of the list, then $X(L)\subseteq X(I)$.
\item Section~P.5: for each $p$ there is a uniform finite bound $K_p$ on the number of complete types of tuples in $X(I)^p$ over the whole exterior $M\setminus X(I)$. We need only this direction of the two-sided theorem.
\end{itemize}

The group notation $G_F$ always means the pointwise stabilizer of the finite set $F$. A subset $B$ is called \emph{named by} $F$ if it is invariant under $G_F$, equivalently definable over $F$. There are only finitely many choices of such $B$ for a fixed $F$, since $G_F$ has finitely many orbits on elements. For $B\subseteq M$ write
\[
 N(B)=\{g\in G:g\text{ fixes every element of }M\setminus B\}.
\]
We call $B$ \emph{supported} if this group acts oligomorphically on $B$, meaning that it has finitely many orbits on $B^p$ for each fixed $p$. The action on $B$ is closed: extend permutations by the identity on the exterior. We use also $N(B)_F=N(B)\cap G_F$, which has the same oligomorphicity property when $B$ is supported.

\section{Supported gluing and finite residuals}

For a closed permutation group $H$ on a countable set put
\[
 H^\circ=\bigcap\{U:U\trianglelefteq H,\ U\text{ open},\ [H:U]<\infty\}.
\]
Use the topology of pointwise convergence on permutations. This is a normal subgroup, preserved by topological isomorphisms. If $L\le H$ with its subspace topology, then $L^\circ\le H^\circ$ by pulling back open normal subgroups of finite index. For a supported group we may take the residual either on its support or on all of $M$, as the topologies agree.

\begin{orbitLemma}[Residual] If $H$ is oligomorphic then so is $H^\circ$.
\end{orbitLemma}

\emph{Proof.} At each arity $p$ every $U$ above has finitely many orbits on $p$-tuples. Its orbit equivalence relation is $H$-invariant by normality. Only finitely many such relations are possible, since $H$ has finitely many orbits on $2p$-tuples. Their intersection is attained by one such $U_p$, by intersecting finitely many subgroups, so has finite index as an equivalence relation.

The intersection relation is exactly the orbit relation of $H^\circ$. Given a match of two $p$-tuples under it and an extra entry on one side, use $U_{p+1}$ to realize the old match and take along the extra entry. The extended match satisfies the intersection relation at arity $p+1$. Use inverses for the reverse extension. Back-and-forth gives a permutation realizing the match and locally in every $U$; each $U$ is closed since it is open in the closed group $H$. This proves the claim. $\square$

We will repeatedly use this consequence of the definition: $H^\circ$ preserves each individual class of any finite $H$-invariant partition of an invariant set of finite tuples (of a fixed length). Indeed the kernel of the action on those classes is open: fix the entries of one representative per class.

\begin{orbitLemma}[Support] Suppose $B$ is named by a finite $A$ and the number of realized types of $B^p$ over $D=M\setminus B$ is finite for each $p$. Then both $B$ and $D$ are supported.
\end{orbitLemma}

\emph{Proof.} The finite type condition still holds over $D\cup A$, by appending the fixed entries of $A\cap B$. Equal types over $D\cup A$ can be matched by $N(B)_A$. To extend a finite match inside $B$ by one further element, one can do it over any finite part of $D$ together with $A$; such matches stay in $B$ since $A$ names $B$. If no extended match worked over all $D\cup A$, finitely many possible extended types allow us to rule each one out by finitely many parameters of $D$, contradicting the preceding sentence. Back-and-forth thus gives the required permutation of $B$ fixing $A\cap B$. Its extension by the identity on $D$ is in $G$ since every finite restriction preserves types. Thus $B$ is supported.

Now $N(B)_A$ is normal in $G_A$ and has finitely many orbits on $B^p$ for each $p$. So $G_A^\circ$ preserves each of those orbits. For every $g\in G_A^\circ$ the restriction $g|B$ therefore agrees locally with $N(B)_A$ and hence is induced by an element of $N(B)_A$, by closedness on $B$. Cancelling that action leaves $g|D$ induced by $N(D)_A$. Since $G_A^\circ$ is oligomorphic by the residual lemma, $D$ is supported. $\square$

\emph{Gluing rule.} Suppose $B$ is supported and named by $A$. Given a finite parent guard $F$, put $E=(F\cap B)\cup A$. Any match on $B$ by $G_E^\circ$ of finite tuples can be made by
\[
 (N(B)_E)^\circ\ \le\ G_F^\circ .
\]
Indeed $N(B)_E$ is normal in $G_E$, and its residual has finitely many orbits on each $B^p$ by the residual lemma. These orbits form a $G_E$-invariant partition, so each is preserved by $G_E^\circ$. The inclusion follows since $N(B)_E$ fixes $F$ pointwise. This applies to sets as well, taking an enumeration and its image. We will apply the same rule on $D$ when it too is supported and sometimes use a smaller guard there.

\section{Cuts built from carriers}

Suppose $I$ is a carrier in $M$, with $2h$ listed terms as in the frame property and an open middle interval $L$ of type $\mathbb Q$ between the two halves. Put into $A$ these $2h$ terms and one central term $a\in L$. Set
\[
 B=\bigcup_{g\in G_A}gX(L).
\]
Then $B$ is named by $A$ and
\[
 L\subseteq B\subseteq X(I).
\]
Indeed the upper inclusion follows from the frame property applied to $I$ and $gI$. All patches in the displayed union contain $a$.

\emph{Claim.} $B$ and its complement are supported.

We include the compression argument to avoid any rate assumption. First, two intersecting patches $S=X(J)$ and $T=X(K)$ have infinitely many terms of $J$ in $T$ or infinitely many terms of $K$ in $S$. Otherwise remove all such terms on both sides. The two remaining sequences are mutually indiscernible by triviality, but still broken by an element of the intersection by persistence, contrary to exclusion.

Orient the pair so that infinitely many terms of $J$ belong to $T$. Given finite $U\subset S$ and finite $D_0\subset M\setminus S$, one can move $U$ into $T$ by an automorphism fixing $D_0$. Choose a finite increasing list from $J$ containing witnesses to all the breaks by members of $U$; call its length $l$. Within the terms of $J$ belonging to $T$, colour increasing lists of length $j$ for $1\le j\le l$ by type over $M\setminus T$. Each palette is finite by Theorem~2. Ramsey gives a list of length $l$ homogeneous for each length. Send the witness list to it over $D_0$ by indiscernibility of $J$ over $D_0$, using triviality. No image of an element of $U$ can lie outside $T$, since it distinguishes equal-length increasing sublists of that target list.

For any finite family of patches sharing a point, this transfer can compress finite data in their union into one patch, fixing a prescribed finite set outside the union and leaving the final patch disjoint from that set. Indeed orient any pair $S\to T$ as above, move all data in $S$ and the common point into $T$, and fix the data outside $S$ and prescribed exterior points. Keep $T$, discard $S$, transport all other patches. The new common point is the image of the old one and all data are still covered. This reduces the number of patches, and we iterate.

Take any finite list of distinct types of tuples in $B^p$ over $M\setminus B$. Choose representatives and a finite exterior set distinguishing them. Use a finite subfamily of the above union covering all representatives, and compress them simultaneously, fixing the distinguishing set. The last patch need not lie inside $B$, but it misses this set. Hence the number of distinct types is at most $K_p$ by Theorem~2. This proves the claim by the support lemma.

\section{Indiscernible sets: support and overlap}

Let $K$ be a countably infinite indiscernible set of singletons. For any singleton $y$, put $\sigma_K(y)=*$ if $K$ is an indiscernible set over $y$; otherwise put $\sigma_K(y)=a$ where removing $a$ repairs indiscernibility over $y$, as in Section~P.2. This is well-defined. In fact $K\setminus\{a\}$ is an indiscernible set over $y,a$ jointly, by triviality. Thus if $y$ breaks $K$, there is an arity at which a list containing $a$ is distinguished over $y$ from a list avoiding it, with $a$ in a specified position. At that arity \emph{any} choices of other distinct terms work. In particular every infinite subset containing $a$ still breaks over $y$ (as a set and in any ordering of type $\mathbb Q$), whereas a subset omitting $a$ does not. This also proves uniqueness. For $y\in K$ we have $\sigma_K(y)=y$.

Write $Y_a^K=\{y:\sigma_K(y)=a\}$. These cells are disjoint on $K$ in the sense that different indices have disjoint cells. They need not cover the whole model. There is no assumption that a uniform arity tests the exceptional index.

\begin{orbitLemma}[Overlap] Suppose $K,H$ are two such sets sharing at least three terms. Then
\[
 Y_a^K=Y_a^H\quad\text{for every }a\in K\cap H.
 \tag{I.1}
\]
Moreover, for any finite $A\subseteq K\cap H$ with at least three terms there is an indiscernible set containing $A$ with infinitely many terms from each of $K$ and $H$.
\end{orbitLemma}

\emph{Proof.} First, for each fixed $x\in K$, only finitely many $y\in H$ have $\sigma_K(y)=x$. Suppose infinitely many do. Fix three common terms. Choose an infinite $K_0\subseteq K$ outside those three and $x$, on which the record of $\sigma_H(u)$ among the three (or none) is constant. Choose a common term $z$ among the three different from that record, $x$ and $\sigma_H(x)$. This is possible: if $x$ is one of the three then $\sigma_H(x)=x$.

Choose $y\in H$ with $\sigma_K(y)=x$ such that $y\ne z,\sigma_H(x)$ and infinitely many $u\in K_0$ have $\sigma_H(u)\ne y$. This excludes at most one extra choice of $y$ since at most one value can occur cofinitely on $K_0$. Choose finitely many such $u$ as pads and a replacement for $x$, sufficient to witness that $y$ distinguishes a list containing $x$ from one omitting it, as above. These lists omit $z$. Neither $y$ nor $z$ is an $H$-support of $x$ or any chosen $u$. Remove the finitely many such supports from $H$. Triviality makes the remaining set indiscernible over $x$ and the chosen $u$ jointly. Hence the same distinction holds with $z$ replacing $y$, impossible since $z$ is another member of $K$ outside the lists. This proves finiteness, symmetrically in both directions.

In fact if $x\in K\cap H$ no $y\in H\setminus\{x\}$ has $\sigma_K(y)=x$. Otherwise take $z$ common and distinct from $x,y$. By the finiteness just proved, infinitely many $u\in K$ avoid both $y,z$ as values of $\sigma_H(u)$. Now use the same replacement argument: $x$ itself has $H$-support $x$ and the lists may again be chosen to omit $z$.

We construct the indiscernible set in the second assertion. If $K\cap H$ is infinite take that intersection. Otherwise choose infinite $K_0\subseteq K\setminus H,\ H_0\subseteq H\setminus K$ so that no member of either has its support in the other, in either direction. This is possible by alternating choices and avoiding finitely many exclusions at each step, using finiteness of incoming supports and uniqueness of outgoing ones. No term chosen has support at a common term by the preceding paragraph. Thus $K_0\cup A$ is an indiscernible set over $H_0$, and $H_0\cup A$ is one over $K_0$, by triviality. Their union is an indiscernible set: transpositions within either set fixing all other terms of the union can be realized in the monster, and they generate all finite permutations of the union by using a common term. Call the resulting set $J$.

If $a$ is common take $A$ containing it. Whenever two indiscernible sets intersect in an infinite set containing $a$, their $a$-cells agree: restriction to the intersection preserves exactly support at $a$ in either set. Apply this first to $K,J$ and then to $J,H$. This proves (I.1). $\square$

In particular $Y_a^K$ in $M$ is named by $a$ and any two other terms of $K$, since an automorphism fixing them transports $K$ to a set with this overlap. The same facts hold when the indiscernible sets are taken in an elementary extension.

\section{Oligomorphic support on cells}

\begin{orbitLemma}[Cell] For each $p$ there are uniformly finitely many types of tuples of $(Y_a^K)^p$ over $M\setminus Y_a^K$. Consequently $Y_a^K$ and its complement are supported.
\end{orbitLemma}

\emph{Proof.} First, a synchronized-column observation. Suppose $(t_i,\bar b_i)_{i\in\mathbb Q}$ is an indiscernible sequence of rows, the $t_i$ enumerate an indiscernible set $H$ and every coordinate of $\bar b_i$ has $H$-support $t_i$. If the marker column $(t_i)$ is indiscernible over $y$ as a $\mathbb Q$-sequence, then the data column $(\bar b_i)$ is indiscernible over $y$.

Indeed, suppose $y$ breaks the data column, and restrict to a bounded open interval containing finite witnesses. Transport this interval onto each of two separated bounded open intervals of the marker sequence by two order automorphisms of the whole marker sequence, extended to monster automorphisms fixing $y$ (use rational endpoints). Denote the two marker intervals by $I_1,I_2$ and corresponding transported data intervals by $L_1,L_2$. Every data coordinate in $L_i$ breaks $I_i$ since the exceptional marker is still present. Also $L_i$ is mutually indiscernible with the other marker interval by joint indiscernibility of the corresponding transported rows on separated ranges. Thus by exclusion, no data coordinate in $L_i$ can break $L_{3-i}$, and by triviality the two data sequences are mutually indiscernible. But $y$ breaks both, a contradiction.

Now suppose the type bound fails. Take arbitrarily many $p$-tuples in $Y_a^K$ distinguished over a common finite exterior subset $D_0$, with $K,a,D_0$ allowed to vary. Remove from $K$ the finitely many supports of $D_0$; the remaining $K'$ contains $a$ and is an indiscernible set over $D_0$. For each tuple move its marker $a$ to a different assigned term $t_i$ of $K'$ by permuting $K'$ over $D_0$ in the monster, carrying the tuple along to $\bar b_i$. Each data coordinate has support $t_i$ on $K'$; all data tuples still have distinct types over $D_0$.

From the arbitrarily long lists of rows $(t_i,\bar b_i)$ thus obtained, retain four actual rows of one example extending to a $\mathbb Q$-indexed indiscernible sequence of rows over the empty set. As in Section~P.5, for every $k$ one can extract $k$ rows homogeneous for increasing-sublist types through length $k$ by finite Ramsey. A diagonal limit of these types, finite in number at each length, gives the infinite sequence by compactness. Its four-row type occurs on an actual sublist, so align by an automorphism. We do not name $D_0$ in the extraction.

The extended marker column is an indiscernible set $H$, since it shares four terms with $K'$ and so cannot be a carrier. By (I.1), every retained data coordinate has support its own marker on $H$. The same holds on all rows, since order automorphisms of the full indiscernible row sequence act transitively on rows. No retained marker is a support of any element of $D_0$ on $H$, again by (I.1). Delete the finitely many rows indexed by those supports, retaining all four matched rows. The remaining marker column is an indiscernible set over $D_0$; the support property continues to hold on the remaining sequence. The synchronized-column observation, applied to each singleton of $D_0$, and triviality make the data column indiscernible over $D_0$. This contradicts the retained distinctions. Apply the support lemma for the last assertion. $\square$

\section{Forgetting a marker on the exterior}

For a cut naming $Y_a^K$ we could use the gluing rule of §3 with $a$ among the defining parameters. But this would charge the exterior child for the very parameter we wish to discard. The following is the stronger rule.

\begin{orbitLemma}[Fresh-marker] Let $A\subset K$ consist of three terms, $a\in K\setminus A$, $B=Y_a^K$ and $D=M\setminus B$. Let $E\subset D$ be finite and contain $A$. Any match of finite tuples from $D$ by $G_E^\circ$ can be made by $(N(D)_E)^\circ$.
\end{orbitLemma}

\emph{Proof.} Fix an arity $p$. For $\bar d,\bar e$ arbitrary $p$-tuples from $M$, choose any $t\in K$ \emph{fresh}, meaning not a support on $K$ of any entry of $E,\bar d,\bar e$. In particular $t\notin A$, since $A\subseteq E$ and each term supports itself. Define $D_t=M\setminus Y_t^K$. Declare $\bar d\sim\bar e$ if they lie in the same orbit of
\[
 (N(D_t)_E)^\circ .
\]
They both lie in $D_t^p$ and $E\subset D_t$. The definition is independent of the fresh choice. All fresh terms have the same type over $E,\bar d,\bar e$ by triviality after removing finitely many supports. An automorphism of $M$ fixing these parameters and matching two fresh terms carries the corresponding cells onto one another, by (I.1) since $A$ stays fixed. Conjugation thus transports the displayed group and preserves the comparison.

This gives an equivalence relation, by using a common fresh marker for any three tuples. It has finite index: fixing a single $t$ fresh over $E$ gives finitely many orbits on $D_t^p$ by the cell and residual lemmas. The number is the same for every $t$ fresh over $E$, by the same conjugation argument. A finite family of pairwise inequivalent tuples can all be tested at one common fresh marker and hence is bounded in size by this number.

We check $G_E$-invariance, even though $K$ itself need not be invariant. If $g\in G_E$, then $H=gK$ shares $A$ with $K$. For any fixed $E,\bar d,\bar e$, use the indiscernible set $J$ of the overlap lemma, containing $A$ and with infinite intersections with both $K,H$. Compare the construction using $K$ with that using $J$: choose a common marker in $K\cap J$ fresh for both. The compared cells agree by (I.1), so the equivalence test is the same. Similarly the test using $J$ equals that using $H$. Thus the relation is unchanged by replacing $K$ by $gK$; by transport it is $G_E$-invariant.

The residual $G_E^\circ$ therefore preserves every equivalence class. But for $\bar d,\bar e\in D^p$, $a$ is itself a fresh marker, so the comparison gives exactly the stated conclusion. $\square$

In particular if $F$ is the old guard, we can take $E=(F\cap D)\cup A$. The matching group in the lemma is contained in $G_F^\circ$, because $N(D)_E$ fixes all of $F$, including the discarded parameters in $B$.

\section{A bounded-guard description of finite sets}

Let $m=\max\{2h+1,4\}$. There is a fixed $b$ such that every finite $W\subset M$ of size at least $b$ contains $4m+4$ terms of a single $\mathbb Q$-indexed indiscernible sequence of distinct points in $M$. Otherwise use arbitrarily large counterexamples, order each, and extract by Ramsey and a diagonal limit as in §6, retaining the specified number of actual terms. Such a sequence can be taken in $M$: take a countable elementary submodel containing the new sequence, identify it with $M$ by $\omega$-categoricity and match the retained finite list by its type. Increase $b$ if necessary to exceed $m+1$.

For a nonempty finite data set $V$ we count its orbit under $G_F^\circ$ for a guard $F$ of size at most $b+m$. The guard need not be disjoint from $V$. Stop with a leaf if $|V|< b$. Otherwise choose
\[
 W=\begin{cases}
 F,& |F|\ge b,\\
 V,& |F|< b.
 \end{cases}
\]
Use the sequence just obtained from $W$.

\begin{itemize}
\item \emph{Carrier case.} Choose a subinterval $I$ of the sequence of order type $\mathbb Q$, and within $I$ frames and $L$ as in §4, with at least $m+1$ chosen terms of $W$ inside $L$ and at least $m+1$ chosen terms outside $I$ strictly to its right. This is possible by density. Use $B,A$ of §4 and $D=M\setminus B$. Both $B$ and $D$ contain at least $m+1$ terms of $W$, since terms to the right of $I$ do not break $I$. For the two children use data $V\cap B,V\cap D$ and guards
\end{itemize}
\[
 E_B=(F\cap B)\cup A,\qquad E_D=(F\cap D)\cup A.
\]
Each child match under the residual of its guard stabilizer can be realized in $G_F^\circ$ supported on that side, by §3.
\begin{itemize}
\item \emph{Indiscernible set case.} Write $K$ for the set of terms. Choose $a$ and three other terms $A$, all among the chosen terms of $W$. Put $B=Y_a^K,\ D=M\setminus B$. Use the same data split and guards
\end{itemize}
\[
 E_B=(F\cap B)\cup A\cup\{a\},\qquad E_D=(F\cap D)\cup A .
\]
Here $a\in B$, all other chosen terms are in $D$, and $B$ is named by $A\cup\{a\}$. Apply §3 to $B$ and §7 to $D$ to realize each child match in $G_F^\circ$ supported on the corresponding side.

Omit empty children. When $W=V$ the split has two nonempty children and each guard increases by at most $m$. When $W=F$ every retained child guard is strictly smaller than $F$. This follows in the first case by dropping at least $m+1$ old parameters and adding at most $m$. In the second case $E_D$ loses at least $a$ and gains nothing since $A\subseteq F\cap D$; $E_B$ omits all chosen terms of $F$ except for the four named ones. Thus the guard bound is maintained and a unary node is possible only when the guard strictly decreases. There are at most $|V|$ leaves, at most $|V|-1$ binary nodes, and a bounded number of consecutive unary nodes anywhere. This is a finite plane tree of $O(|V|)$ nodes.

Thus every child guard $E$ satisfies $|E|\le b-1+m$ if $|F|<b$, and $|E|<|F|$ otherwise. We detail why only a bounded amount of information is needed per node. For each possible $F$ the leaf orbits are bounded in number by oligomorphicity of $G_F^\circ$. At internal nodes the entire splitting instruction consists of the case, the defining list of at most $m$ parameters, the cut itself, and the activity flags for the two sides. The set $B$ is named by the defining list; thus for each fixed list there are only finitely many choices for $B$ by oligomorphicity, uniformly over lists by the finite number of list orbits under $G$. Hence there are only finitely many $G_F^\circ$-orbits of instructions. The number of possibilities at both leaves and internal nodes is uniformly bounded over all guards of the allowed sizes, since there are only finitely many $G$-orbits of such guards and conjugation respects the residuals.

For each guard fix representatives of these possibilities, indexed from a common finite palette. Given a split, normalize it to its representative by $G_F^\circ$, taking along both data subsets, and recurse on the transported subsets with the child guards determined by that representative. For the indiscernible set case the representative retains the required property of coming from some $K$; there is no need to record $K$ itself. By induction each labelled tree at a specified guard determines at most one orbit under the corresponding residual. Indeed after normalizing the split the child matches can be realized independently on the two sides by the rules above; composing them gives a parent match. This preserves all relations at once, regardless of arity.

There are at most exponentially many such trees: a preorder traversal with node labels and child flags is a word of length $O(|V|)$ over a fixed finite alphabet. Starting at $F=\varnothing$ proves the desired upper bound even for $G^\circ$-orbits, hence for $G$-orbits.

\section{The large side of the gap}

Braunfeld and Laskowski~\cite[Theorem 5.3]{Char} give a lower bound
of order at least $\lfloor n/k\rfloor!$ by coding bipartite graphs
with $n$ edges and no isolated vertices. As they note in~\cite[Remark 5.4]{Char}, the number
of such graphs is at least $(n/(\log n)^{2+\varepsilon})^n$ for every
$\varepsilon>0$ and all sufficiently large $n$, by Cameron, Prellberg
and Stark~\cite[Proposition 7.1]{CPS}. The proof in~\cite[Section 7]{CPS}
uses graphs on about $n/\log n$ vertices and gives a lower bound with
logarithm $n\log n-2n\log\log n+O(n)$. We use the same scale.

Bodor, Braunfeld and Hanson~\cite[Lemma 3.19]{BBH} count tuple orbits
directly from a coding configuration for stable structures that fail
monadic stability. We adapt their count to set orbits, replacing
singleton anchors by tuples and dispensing with the stability assumption.

Indeed, failure of monadic NIP gives tuple coding as in Braunfeld and Laskowski~\cite[proof of Theorem 2.12]{Ind}: fixed-length tuples $a_i,b_j$ and \emph{singletons} $c_{kl}$ with a formula $\phi$ (possibly using fixed finite parameters) such that
\[
 \phi(a_i,b_j,c_{kl})\quad\Longleftrightarrow\quad(i,j)=(k,l).
\]
All finite tables are realized in $M$. For an $s$-by-$s$ table with $s=\lfloor n/\log n\rfloor$, list all distinct entries of the row and column tuples and parameters in a prescribed order, say $\ell=O(s+1)$ points. The $s^2$ cells are distinct. Discard cells among the listed points and add any $n-\ell$ of the remaining cells to the list as an unordered set. Distinct choices are distinguished over the list by the formula. Each orbit of underlying $n$-sets permits at most $n^\ell$ markings by an ordered list. Hence
\[
 f_M(n)\ge n^{-\ell}\binom{s^2-\ell}{n-\ell}
 \ge n^{-\ell}\left(\frac{s^2-\ell}{n-\ell}\right)^{n-\ell}
 \ge \left(\frac{c n}{(\log n)^2}\right)^n
\]
for some $c>0$ and all large $n$, since $\ell\log n=O(n)$. This proves the stated gap. $\square$

\Needspace{10\baselineskip}
\section*{Part P. Two-sided type bounds at order patches}
\setcounter{section}{0}
\renewcommand{\theHsection}{P.\arabic{section}}
\renewcommand{\thesection}{P.\arabic{section}}

\section{Statement and inputs}

Let $T$ be a complete $\omega$-categorical monadically NIP theory, in a countable language with no arity bound. Monadic NIP means that all expansions of models by unary predicates are NIP. Work with real elements in a model $M$. A \emph{carrier} is a $\mathbb Q$-indexed indiscernible sequence $I=(a_t)$ of distinct singletons, not an indiscernible set. Indiscernibility concerns \emph{complete} types of increasing lists; for a set one requires invariance under all reorderings as well. A singleton $y$ \emph{breaks} a sequence if it is not indiscernible over $y$. Define the order patch and its exterior by
\[
 S=X(I)=\{y\in M:y\text{ breaks }I\},\qquad D=M\setminus S .
\]

\begin{mainthm} For every fixed $p$ there is $K_p=K_p(T)<\infty$ such that
\[
 |\{\operatorname{tp}(\bar a/D):\bar a\in S^p\}|\le K_p,\qquad
 |\{\operatorname{tp}(\bar b/S):\bar b\in D^p\}|\le K_p
\]
simultaneously for every $M,I$. Moreover every break on a carrier persists under all finite deletions, and persists by a cut comparison requiring a bounded number of terms, uniformly over the carrier, singleton and model.
\end{mainthm}

There is no asserted bound on how $K_p$ varies with $p$. In particular the statement alone does not supply a finite-state description of arbitrary-arity relations. No definability of the patch is assumed.

We may work in a sufficiently saturated and strongly homogeneous elementary extension; we will use automorphisms on countable sequences as well as on finite tuples. Membership in a patch for a given real element of the original model does not change, and any finite collection of distinct types over the opposite side can be distinguished by a finite subset of that side. Recall also that $T$ has only finitely many complete types in any fixed finite number of variables over the empty set, and these are isolated.

The external input is Braunfeld and Laskowski (Theorem 2.12)~\cite{Ind}, denoted by BL. We use:

\begin{enumerate}
\item \emph{Cut.} Given a $\mathbb Q$-indexed indiscernible sequence and a singleton $y$, some $c\in\mathbb R\cup\{\pm\infty\}$ makes the sequences strictly to either side mutually indiscernible over $y$ and also the term at $c$ if present. Mutual indiscernibility means that each sequence is indiscernible over all entries of the other, with any displayed base added.
\item \emph{Triviality.} An indiscernible sequence without endpoints which is indiscernible over each singleton of a set is indiscernible over the whole set.
\item \emph{Exclusion.} No singleton breaks two mutually indiscernible sequences, including sequences of tuples. This is the dp-minimality criterion recalled just before BL Definition 2.1.
\item \emph{Widening.} Given a $\mathbb Q$-indexed indiscernible sequence $(a_t)$ and a singleton $y$, one can take $s$ in the Dedekind completion, and an indiscernible paired sequence $(a_t,b_t)$ on $\mathbb Q\cup\{s\}$ with $b_s=y$, extending the old first column. See BL proof of (1) implies (2) in Theorem 2.12. If $y$ breaks the original sequence, $s$ cannot be an endpoint.
\end{enumerate}

\emph{Comparison with earlier results.}

\begin{itemize}
\item In Braunfeld and Laskowski~\cite{Char}, Lemma 2.15 bounds the number of complete $k$-types of the tail over an initial segment and a model $M$ in an $M$-f.s. sequence by $\beth_2(|M|)$. Section 4.1, especially Definitions 4.2–4.3 and Lemma 4.4, obtains a bound $\beth_2(|T|)$ for types of tuples outside $A_J$ over $A_J$ for finite $J$ in a suitable partition along disjoint indiscernible tuples indexed by a well-order with maximum; there they compare the partition-width result of Blumensath~\cite{Blum}. This is important prior work on exactly the strategy of counting types across a decomposition. The distinction here is a \emph{finite} bound at each fixed arity, in \emph{both} directions for the \emph{prescribed} patch of any carrier, using $\omega$-categoricity. It is not a finite bound for types of all lengths combined. Their §5, Theorem 5.3 and Remark 5.4, concerns in particular the large age growth forced by failure of monadic NIP under quantifier elimination; we are not counting the age here.
\item Laskowski~\cite{ref1}, Theorem 3.12, gives an orthogonal decomposition of global invariant types into finitely satisfied, generically stable and definable parts. Theorem 4.4 and Corollary 4.5 treat nonforking over models; Theorem 5.4 and Corollary 5.6 give triviality results over arbitrary sets, and Theorem 6.2 is a density result for definable types. Here we count realized types without assuming invariance or nonforking with respect to a specified base.
\item BL Proposition 2.21 treats uniqueness of the cut on sequences without endpoints. Persistence on our carriers is already a consequence of Simon (Lemmas 2.7 and 2.10)~\cite{Simon}: a non-totally-indiscernible singleton sequence in a dp-minimal theory is distal, so deleting a single internal term cannot hide a break. Section 3 includes a direct proof for convenience. The uniform arity tests and transport of patches are used to pass to finite bounds without a finite language or a quantifier-elimination requirement.
\end{itemize}

\section{Order and cut tests}

On every carrier there is an increasing list of some length $r$ such that swapping two adjacent positions changes its type. Otherwise all adjacent transpositions of every increasing list would extend to automorphisms, hence so would all permutations. Given this test, one can read the order of any two terms inside a range with sufficiently many fixed \emph{pads} (other terms) at its two ends: put the two terms into the adjacent positions and take the preceding and following positions from the respective pads. This is an order test with parameters, not a claim of parameter-free binary orderability. In particular, every term of a carrier breaks it persistently: take that term as one member of the tested pair and vary the other across it, avoiding any finite deletions.

Say a break is \emph{persistent} if the sequence remains broken after every finite deletion. For an indiscernible sequence and a singleton $y$, omit the possible term at the cut of BL 1. The type over $y$ of any increasing list of fixed length now depends only on the number of its terms strictly on the left, by mutual indiscernibility. For a persistent break these types are unequal for some two \emph{adjacent} counts. Thus the cut has infinite sides, and there is a formula testing between lists of the form
\[
 \text{$u$ terms on the left},\quad
 \text{one moving term},\quad
 \text{$v$ terms on the right}
\]
in increasing order, according as the moving term lies strictly to the left or strictly to the right. Arbitrary choices respecting this description give the same test. We call this a cut test of length $u+1+v$. Conversely, if the break is not persistent then removing just the cut term suffices: all feasible counts can be realized avoiding any specified finite deletion set. In particular a nonpersistent break requires a term at the cut.

\begin{orbitLemma}[Uniform order] There is a bound $r_0$ for the necessary order-test length on all carriers.
\end{orbitLemma}

\emph{Proof.} First consider a countably infinite indiscernible set $K$. After removing at most one term it remains an indiscernible set over any given singleton $y$. Indeed enumerate it in order type $\mathbb Q$. A persistent cut test is impossible: with fixed pads it distinguishes arbitrarily many terms on either side, and permutations fixing the pads can prescribe arbitrary truth tables on any prescribed number of the middle terms by moving $y$ (take at least that many terms on each side). This contradicts NIP. After the possible single deletion the remaining sequence is indiscernible over $y$; it must be an indiscernible \emph{set} over $y$, since otherwise an adjacent transposition test over $y$, applied to arbitrarily many disjoint ordered pairs with fixed pads, gives arbitrary truth tables by independently swapping their entries and moving $y$. Both arguments use a fixed formula, with pads included as parameters if necessary.

A carrier and such a $K$ cannot share four terms. Order the four by the carrier. For each potential pad before all four record which one of the four, if any, has to be removed from $K$ for this pad. Take as many pads as needed with constant record; likewise after all four. Removing all the exceptional terms for these finitely many pads leaves at least two of the four, and the remaining set is indiscernible over all pads simultaneously. Indeed any enumeration of it of order type $\mathbb Q$ is indiscernible over all pads by BL 2, and enumerations can be chosen to compare lists in any orders. More explicitly, two arbitrarily ordered lists can each be compared to the same disjoint third list by choosing the two enumerations separately. The two surviving common points can therefore be swapped over the pads, contradicting the order test.

If order-test lengths were unbounded, carriers whose increasing lists through length $n$ are fully symmetric would exist for arbitrarily large $n$. Passing to a common increasing four-type, compactness gives an infinite indiscernible set containing a tuple of that four-type. Transport it onto the four actual terms of one carrier by an automorphism, a contradiction. $\square$

\section{No exceptional-only breaks on carriers}

\begin{orbitLemma}[Persistence] On a carrier every break is persistent.
\end{orbitLemma}

\emph{Proof.} Suppose $y$ breaks $I$ only at an exceptional index $t$: deleting $a_t$ gives indiscernibility over $y$. An increasing list containing $a_t$ then differs in type over $y$ from lists of the same length omitting it. Fix a distinguishing formula and keep the preceding and following entries as pads. In a small open interval about $t$ between those pads, the resulting formula $\psi(x,y)$ with the pads as suppressed parameters picks out exactly $a_t$ among the terms $x$ of that interval. Add outer pads if needed so that the order test also works throughout the interval.

Choose any $m$ distinct indices $v_j$ there. Applying order automorphisms of $I$ fixing the pads and sending $t$ to $v_j$, realized by ambient automorphisms, obtain $b_j$ in place of $y$. Thus $\psi(a_{v_i},b_j)$ holds exactly for $i=j$, and the sequence with $a_{v_j}$ removed is indiscernible over $b_j$. Let $U$ be $I$ with all $m$ chosen terms removed. It contains the pads, is dense without endpoints and is indiscernible over the whole list $(b_j)$ by BL 2.

Choose $m$ ordered disjoint pairs of increasing markers from $U$ inside the interval (the pairs occur one after another). For each $i,j$ take another list of $2m$ increasing markers from $U$ in the interval, with precisely pair $i$ straddling $v_j$. Map this source list to the chosen markers by an automorphism fixing all pads and all $b_j$; it exists by indiscernibility of $U$ including the pads. Denote the image of $a_{v_j}$ by $c_{ij}$.

On the entries $c_{ij}$, the comparison saying a given target marker pair $k$ straddles the entry, conjoined with $\psi(\text{entry},b_l)$, holds precisely for $(k,l)=(i,j)$. For the comparison use the order formula twice with the fixed pads. The images need not be terms of the original sequence: the truth table follows by transport. In particular these entries are distinct.

Selecting an arbitrary subset of the cells by a new unary predicate and existentially quantifying the tested entry in that predicate therefore realizes every binary $m$-by-$m$ table. The formulas and number of pads do not change with $m$. Choosing tables containing all profiles on arbitrarily many columns and applying compactness gives IP in a unary expansion, a contradiction. $\square$

In particular $X(I)$ equals the patch defined using persistent breaks. For a subsequence $L$ of order type $\mathbb Q$ we have $X(L)\subseteq X(I)$.

\section{Transport of patches}

We use repeatedly the following implication. Suppose $I_1,I_2$ are mutually indiscernible, $L_1,L_2$ are indiscernible sequences without endpoints (possibly of tuples), and for each $i$ every coordinate of every term of $L_i$ breaks $I_i$, while $L_i$ and $I_{3-i}$ are mutually indiscernible. Then $L_1,L_2$ are mutually indiscernible. Indeed no coordinate of $L_i$ can break $L_{3-i}$ by BL 3, and BL 2 finishes.

\begin{orbitLemma}[Frame] Put $h=r_0+2$. Suppose two carriers $I,J$ have in common two ordered lists of $h$ terms each, the lists appearing in the same order, the first before the second on both carriers. If $L$ is a $\mathbb Q$-indexed subsequence of $J$ between the lists, then $X(L)\subseteq X(I)$.
\end{orbitLemma}

\emph{Proof.} Suppose $y$ breaks $L$ but not $I$. Choose two separated open intervals $I_1<I_2$ of $I$, both of order type $\mathbb Q$. They are mutually indiscernible. Take two copies of $J,L$ by automorphisms fixing $y$ as follows, prescribing the common lists by indiscernibility of $I$ over $y$:

\begin{itemize}
\item For the first copy send all listed terms except the last into $I_1$, and the last into $I_2$.
\item For the second send all except the first into $I_2$, and the first into $I_1$.
\end{itemize}

In each case respect the order within and between the two lists. Write $J_i,L_i$ for the images. Every member of $L_i$ breaks $I_i$: with pads from its two lists in $I_i$ the order test on $J_i$ distinguishes an inner listed term just before the middle range from one just after it, using that member as the comparison point. We reserved enough terms on each side even after setting one aside for the other interval. By BL 3 no such member breaks $I_{3-i}$, so $I_{3-i}$ is indiscernible over $L_i$ by BL 2. Conversely one term of $I_{3-i}$ lies on $J_i$ beyond the range of $L_i$, so $L_i$ is indiscernible over it. All terms of $I_{3-i}$ have the same type over $L_i$, hence $L_i$ is indiscernible over each and by BL 2 over all of $I_{3-i}$. The implication above yields mutual indiscernibility of $L_1,L_2$, yet $y$ breaks both. $\square$

\begin{orbitLemma}[Column] Suppose $(a_t,\bar z_t)_{t\in\mathbb Q}$ is indiscernible, $I=(a_t)$ is a carrier and every coordinate of every $\bar z_t$ breaks $I$. Then $Z=(\bar z_t)$ is indiscernible over the exterior of $I$. Each single-coordinate column $Y=(z_t^j)$ is a carrier with $X(Y)=X(I)$.
\end{orbitLemma}

\emph{Proof.} If $y$ breaks $Z$ but not $I$, restrict the rows to a bounded open subinterval on which $y$ still breaks $Z$ (take it around finite witnesses). Apply two order automorphisms of the \emph{whole} $I$, extended to ambient automorphisms fixing $y$, sending this subinterval onto two separated bounded open intervals $I_1<I_2$. Use rational endpoints throughout. Write $L_i$ for the image of the corresponding $Z$-subsequence. Each coordinate in $L_i$ breaks $I_i$ since the restricted joint sequence is isomorphic to the original as an indiscernible sequence. The opposite interval and $L_i$ are mutually indiscernible by the transported joint indiscernibility on separated ranges: the whole first column remains $I$. Now the same implication as in the frame lemma gives a contradiction. Use BL 2 to obtain exterior indiscernibility.

Each $Y$ has distinct terms, since a constant column would not break $I$. For the cut test on $I$ over $z_t^j$ the break occurs at index $t$: away from it, joint indiscernibility makes increasing lists depend only on the number of indices below $t$, and by §3 some adjacent counts differ. The very same test works at every index. Thus $Y$ cannot be an indiscernible set. Otherwise take arbitrarily many of its terms on both sides of a fixed moving marker of $I$ with pads of $I$ outside all these indices. The test separates the two halves of the $Y$-terms, so arbitrary permutations of these terms moving the marker and pads as parameters contradict NIP. Finally, if $Y$ were indiscernible over $I$ then $I$ would be indiscernible over $Y$: to compare two finite lists from $I$ with a fixed list from $Y$, first move the latter to the left of both over $I$, and apply joint indiscernibility there. So some term of $I$ breaks $Y$ by BL 2 and all do by joint indiscernibility. Applying the first assertion in both directions to the paired singleton columns proves equality of patches. $\square$

\begin{orbitLemma}[Uniform cut] For a bound $q=q(T)$, every break on every carrier has a cut test of length at most $q$.
\end{orbitLemma}

\emph{Proof.} Otherwise choose examples $I_n,y_n$ with no cut test of length at most $n$. Use BL 4 to widen $I_n$ into a paired indiscernible with $y_n$ in the second column. The extended index order still has type $\mathbb Q$. Away from the index paired with $y_n$, the first-column types over $y_n$ depend only on the left count there, and both sides have infinitely many original terms. The counts must agree through length $n$: any difference would yield an adjacent-count test on original terms avoiding the paired index. Some longer test still exists by persistence, so by joint indiscernibility and the column lemma the second column is a carrier as well.

Pass diagonally to a limit paired sequence $(I,Y)$ by compactness and finiteness of each arity's types, so for each length its increasing joint type occurs eventually along the subsequence. Both columns remain carriers by the uniform order lemma. Each $Y$-term now leaves $I$ indiscernible after deletion of its paired index, hence leaves $I$ indiscernible by §3. By BL 2 and the shifting argument of the column lemma the two columns are mutually indiscernible. Consequently $X(I)$ and $X(Y)$ are disjoint by BL 3.

But we can match $2h$ actual paired rows from a sufficiently late widened sequence to $2h$ rows of this limit, by an automorphism. On each column apply the frame lemma with the first and last $h$ matched terms as the two lists. Each transported central patch (on the intervening open interval of indices) must be contained in the corresponding limit patch. Those central patches coincide by the column lemma on the restricted paired sequence, and are nonempty. This is a contradiction. $\square$

\section{From the patch toward its exterior}

Suppose the first bound of the theorem fails for a fixed $p\ge1$. Obtain arbitrarily many tuples of $S^p$ with distinct types over a common finite subset $D_0$ of the exterior, allowing $I,D_0$ to vary between examples. By BL 2, $I$ is indiscernible over $D_0$.

If there are $m$ such tuples, choose $m$ increasing markers $a_1,\ldots,a_m$ along $I$, reindexing this finite list for convenience. For each $i$ move the $i$th tuple by an automorphism fixing $D_0$ to a tuple $\bar x_i$ such that each of its coordinates has the following property on the markers:

\begin{itemize}
\item a cut test of length at most $q$ reads the first $i$ markers as left and the later ones as right, whenever we use an increasing selection of the markers with the required pads on the required sides.
\end{itemize}

Indeed take a source list of $m$ terms with the first $i$ strictly before \emph{all} the cuts of the tuple and the rest strictly after all of them, and map the list to the fixed markers over $D_0$. There is no need for an actual cut of the image on the full original sequence, nor for the images to remain in $S$. The property just stated is inherited on any ordered sublist containing row $i$, with its new rank in place of $i$. The types of the image tuples over $D_0$ are still distinct.

Take the rows $(a_i,\bar x_i)$. For any fixed length $l$ one can find an actual $l$-row sublist extending to a $\mathbb Q$-indexed indiscernible sequence of rows over the empty set. Indeed for arbitrarily large $k$ extract $k$ rows homogeneous for complete increasing-sublist types through length $k$ by finite Ramsey, starting from sufficiently many rows. There are only finitely many colours at each length. A diagonal limit gives an infinite indiscernible by compactness; for the prescribed $l$, its type occurs on an actual sublist, so an automorphism aligns the rows. In this extraction $D_0$ is \emph{not} named, but on the aligned finite sublist its original distinctions are retained.

Take $l\ge 2h+2q+4$. The first column $J$ of the extension is a carrier because its restriction includes an order test from $I$, by the uniform order lemma. In a middle row each data coordinate breaks $J$: take its row marker as a left moving term, the next marker as a right moving term, and sufficiently many earlier and later markers as the pads for that row's cut test. This works in the remaining order even if the selected sublist skipped arbitrarily many original markers. By joint indiscernibility every data coordinate breaks $J$ in every row. This remains true on restricting the rows to the open interval between the initial $h$ and final $h$ matched rows, by joint indiscernibility again. Write $L$ for this central first-column sequence. The frame lemma gives $X(L)\subseteq X(I)$; hence $D_0$ is exterior to $L$. By the column lemma the central data sequence is indiscernible over $D_0$, contradicting the distinctness of the types of two matched central rows.

\section{From the exterior toward the patch}

Suppose instead that arbitrarily many $p$-tuples of $D$ have distinct types over a common finite $U\subseteq S$. Again $I$ is indiscernible over all row entries by BL 2. Choose a list $F$ of $2(q+1)$ terms of $I$, the first $q+1$ strictly before all the cuts of $U$, the rest strictly after them all. Every member of $U$ breaks indiscernibility on this list by the bounded cut tests: there is room for both moving terms and all pads.

We can retain two actual rows of one such example in a $\mathbb Q$-indexed indiscernible sequence $J$ of $p$-tuples, and simultaneously retain its actual $F$ in a $\mathbb Q$-indexed sequence $I'$ of singletons, so that $I',J$ are mutually indiscernible. Here are the extraction details. For each arbitrarily large $k$ choose an example with sufficiently many rows. Colour increasing sublists of rows of each length up to $k$ by their complete joint type with the same $k$ increasing markers of $I$. The finite palette sizes depend only on $T,k,p$. Take $k$ rows homogeneous for all these colourings by finite Ramsey. Since $I$ is indiscernible over the row entries, the same colours work with \emph{any} increasing $k$ markers. Thus the joint type of lists of up to $k$ rows with up to $k$ increasing markers depends only on their two lengths. A diagonal limit of these types gives the mutually indiscernible sequences by compactness. The type of two rows with $2(q+1)$ markers occurs in an actual example, in particular using its chosen $F$, so we can match the two rows and $F$ by an automorphism. No uniform bound on the size of $U$ was used.

Now each member of that example's $U$ breaks $I'$ because $F$ was retained. By BL 3 it cannot break $J$, so BL 2 makes $J$ indiscernible over $U$. The two actual retained rows had distinct types over $U$, the last contradiction. This proves the theorem. $\square$

\Needspace{10\baselineskip}
\section*{Declarations}
\declaration{Formal verification and availability}
Lean verifies the equivalence and the quantitative lower bound in Part I for automorphism orbits on unordered sets. The statement uses the oligomorphic formulation of categoricity. For Theorem~2 of Part~P, \texttt{part\_p} proves both uniform type bounds over the opposite side of the patch. It also gives a bounded cut comparison that persists under every finite deletion.
The \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/formalization/P25a-SCOPE.md}{formalization notes}
in the \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/projects/monadic-nip-orbits/EXPONENTIAL.md}{archived version}~\cite{Archive}
describe the original verification. The accompanying package contains 213 Lean source files, including two replay tools.

\kiwideclarations{Archive}{the orbit-growth equivalence and gap}{OpenAI's GPT-6.3 Astra drafted and revised the manuscript. Anthropic's Claude reviewed three successive drafts.}

\end{document}